\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A 43-point counterexample to Conjecture H}}
\newcommand{\D}{\mathcal D}
\newcommand{\norm}[1]{\lVert#1\rVert}
\begin{document}
\begin{center}
{\LARGE\bfseries A 43-point counterexample to Conjecture H}
\end{center}
\medskip

Ellis, Filmus and Friedgut conjectured that the optimized weighted Hoffman bound on every downset equals the size of its largest intersecting subfamily \cite[\S5, Conjecture~H]{EFF}. LaPierre \cite[\S3]{LaPierre2026} gives two 21-point counterexamples. One has a Lean-verified proof of the gap. The other works even for Schrijver's stronger bound $\vartheta'$. Here we give a 43-point example in which membership depends only on two set sizes.

\paragraph{The family.} Split the ground set into two blocks $X,Y$ of sizes $2r+1$ and $n$, where $r,n\ge1$. For integers $0\le a<b\le n$, let $\D$ consist of all $F\subseteq X\cup Y$ satisfying
\begin{equation*}
 \boxed{\quad |F\cap Y|\le
 \begin{cases}
 b & \text{if } |F\cap X|\le r,\\
 a & \text{if } |F\cap X|>r.
 \end{cases}\quad}
\end{equation*}
Taking a subset can only decrease the left side and increase or preserve the right side, so $\D$ is a downset. Let $G$ be the graph on its nonempty members in which disjoint sets are adjacent. By Chv\'atal's conjecture, now a theorem \cite[\S2]{EFF}, the maximum size $\alpha(G)$ of an intersecting subfamily equals the size of a largest star, the family of all members containing a given point.

Write $\binom{n}{\le k}=\sum_{i=0}^k\binom ni$, with an empty sum equal to zero. By complementation, exactly $2^{2r}$ subsets of $X$ have size at most $r$, and equally many have size greater than $r$. A fixed point of $X$ occurs in $\binom{2r}{\le r-1}$ of the former. Counting separately in the two halves gives the star sizes
\begin{align*}
 t_X&=\binom{2r}{\le r-1}\binom{n}{\le b}
 +\left(2^{2r}-\binom{2r}{\le r-1}\right)\binom{n}{\le a}\,,\\
 t_Y&=2^{2r}\left(\binom{n-1}{\le b-1}+\binom{n-1}{\le a-1}\right).
\end{align*}
Thus $\alpha(G)=\max\{t_X,t_Y\}$.

\paragraph{The Lov\'asz theta number.} The graph used for the Hoffman bound also includes $\varnothing$, which has a loop and is adjacent to every other vertex. In this setting the optimized weighted Hoffman bound equals $\vartheta(G)$ \cite[\S5]{EFF}. 

By Lov\'asz's characterization \cite[Theorem~5]{Lovasz},
\begin{equation*}
 \vartheta(G)=\max\sum_{F\in V(G)}\langle h,u_F\rangle^2\,,
\end{equation*}
where $h$ and the $u_F$ are unit vectors in a common Euclidean space of arbitrary dimension, with $u_F\perp u_{F'}$ whenever $F$ and $F'$ are disjoint.

As in Cabello, Severini and Winter \cite[after (3)]{CSW2014}, assign a subspace $V_F$ to each vertex so that disjoint sets receive orthogonal subspaces. For any unit vector $h$ we have
\begin{equation*}
 \vartheta(G)\ge\sum_{F\in V(G)}\norm{P_{V_F}h}^2\,.
\end{equation*}
Indeed, take $u_F$ in the direction of the projection $P_{V_F}h$. Then $\langle h,u_F\rangle=\norm{P_{V_F}h}$. For each zero projection use a separate new coordinate direction orthogonal to the original space.

\newpage
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\noindent\textbf{The projections.} The following construction is a special case of the general construction appearing in LaPierre \cite[\S2, equation~(1)]{LaPierre2026}.

Work in $\mathbb R^{X\cup Y}$. Let $E_F$ be the space of vectors supported on $F$, and let $k$ equal $c>0$ on $X$ and $-1$ on $Y$. Any two sets containing a majority of $X$ meet. Give them the extra direction $k$ and make all remaining spaces perpendicular to it by taking
\begin{equation*}
 V_F=\begin{cases}
 E_F\cap k^\perp & |F\cap X|\le r,\\
 E_F+\operatorname{span}\{k\} & |F\cap X|>r.
 \end{cases}
\end{equation*}
Indeed, if $F,F'$ are disjoint, one of them, say $F$, contains at most $r$ points of $X$. Then $V_F$ is perpendicular to both $E_{F'}$ and $k$, hence to $V_{F'}$.

\paragraph{Choosing the unit vector.} For any set $F$ meeting both blocks, define
\begin{equation*}
 w_F=\frac{\mathbf 1_{F\cap X}}{|F\cap X|}+c\,\frac{\mathbf 1_{F\cap Y}}{|F\cap Y|}\,.
\end{equation*}
This vector is perpendicular to $k$ since the two blocks contribute $c$ and $-c$. Take $h$ to be $w_{X\cup Y}$ normalized to unit length.

The projection of $h$ onto $E_F\cap k^\perp$ is constant on each part of $F$ by symmetry, so it is a multiple of $w_F$. Since $\langle w_{X\cup Y},w_F\rangle=\norm{w_{X\cup Y}}^2$, its squared length is
\begin{equation*}
 f(F)=\frac{\langle h,w_F\rangle^2}{\norm{w_F}^2}
 =\frac{1/|X|+c^2/|Y|}{1/|F\cap X|+c^2/|F\cap Y|}\,.
\end{equation*}
If $F$ misses a block, the restriction of $h$ to $F$ is proportional to that of $k$, so $f(F)=0$.

For $F$ containing a majority of $X$, we have $V_F^\perp=E_{F^c}\cap k^\perp$. Thus Pythagoras gives
\begin{equation*}
 \vartheta(G)\ge
 \sum_{\substack{F\in\D\\ |F\cap X|\le r}} f(F)
 +\sum_{\substack{F\in\D\\ |F\cap X|>r}}\bigl(1-f(F^c)\bigr)\,.
\end{equation*}

\paragraph{The 43-point example.} Take $(r,n,a,b,c)=(7,28,11,15,4)$. The star sizes are
\begin{equation*}
 t_X=1{,}700{,}262{,}928{,}292,\qquad t_Y=1{,}700{,}593{,}221{,}632\,.
\end{equation*}
Group the sets by their two intersection sizes. Each group contributes the value of its summand times the group size $\binom{15}{|F\cap X|}\binom{28}{|F\cap Y|}$. Rounding each group total down to three decimal places gives
\begin{equation*}
 \vartheta(G)\ge 1{,}395{,}438{,}809{,}704.093+305{,}304{,}630{,}156.480
 >\max\{t_X,t_Y\}=\alpha(G)\,.
\end{equation*}
This disproves Conjecture~H. \hfill$\square$
\begingroup\small\raggedright

\endgroup
\end{document}